\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Salem polynomial with no monic trace interlacer after any cyclotomic supplement},pdfauthor={Xuchen Zhang}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{calculation}[theorem]{Calculation}
\newcommand{\Z}{\mathbb Z}

\newcommand{\trunc}{\operatorname{trunc}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ee}{\mathbf e_0}
\newcommand{\dd}{\,d}
\title{\vspace{-10mm}\LARGE\bfseries A Salem polynomial with no monic trace interlacer after any cyclotomic supplement}
\author{Xuchen Zhang}
\date{\small 23 December 2026 \quad$\cdot$\quad Unrefereed preprint}
\begin{document}
\maketitle

\begin{abstract}
Chen asked whether every Salem polynomial admits a monic strict integral trace interlacer after some finite cyclotomic supplement. We give a counterexample of degree 44. For its Salem root \(u\), we exclude every probability measure on \([-2,2]\cup\{u+u^{-1}\}\) with integral power moments and positive mass at the exterior point. One finite computation bounds this mass from above. A second tests a block of 103 consecutive moments whose starting index depends on the mass and can be arbitrarily large. This removes any bound on the orders or number of cyclotomic factors. The minimum positive leading coefficient of a strict integral interlacer is two, already attained without a supplement.
\end{abstract}

\section{The counterexample}
Consider the reciprocal polynomial
\begin{equation}\label{poly}
 P(z)=z^{44}-z^{43}-z^{37}-z^{33}+z^{25}+z^{22}+z^{19}-z^{11}-z^7-z+1.
\end{equation}
Write \(P(z)=z^{22}F(z+z^{-1})\). Its unique real root above one is
\(u=1.285199\ldots\), and we put \(A=u+u^{-1}\). We verify the algebraic data below.
For \(j\ge1\) let \(\Psi_j\) be the minimal polynomial of
\(\zeta+\zeta^{-1}\) for a primitive \(j\)-th root of unity \(\zeta\).
In particular \(\Psi_1=X-2\) and \(\Psi_2=X+2\).
Following Chen \cite[p.~2]{Chen}, for any finite set \(I\) of positive integers put
\[
 Q_I=F\prod_{j\in I}\Psi_j.
\]
A strict integral interlacer is a polynomial in \(\Z[X]\) of degree \(\deg Q_I-1\)
having a zero in every open gap between consecutive zeros of \(Q_I\).

\begin{theorem}\label{main}
There is no positive Borel probability measure \(\nu\) satisfying
\[
 \supp\nu\subseteq[-2,2]\cup\{A\},\qquad
 \nu(\{A\})>0,\qquad \int X^j\dd\nu\in\Z\quad(j=0,1,2,\ldots).
\]
Consequently no \(Q_I\) has a monic strict integral interlacer. Over all \(I\)
the minimum positive leading coefficient of a strict integral interlacer is two,
attained for \(I=\varnothing\).
\end{theorem}

This answers the existence question in \cite[\S9.5]{Chen} negatively.
Here \(u>20/17\), outside Chen's small-spectrum classification.
The argument concerns one Salem number. The strong Lehmer problem remains open.

\subsection*{Prior results and scope}
The polynomial is known. It occurs as no.~31 in Boyd's table \cite{BoydTable}
and no.~32 in Mossinghoff's list \cite{Moss}.
Boyd \cite[\S5, p.~1255]{Boyd} already reported its absence from the
exponent-two construction. McKee and Smyth \cite[Theorem~7.3]{MS} obtain
every Salem number using an interlacing quotient in a different equation,
without prescribing \(Q_I\) as the denominator. Huang \cite{Huang} gives
degree bounds for finite integral-moment representations as the exterior
parameter tends to one.

A particularly close comparison is T.~A.~Salem \cite[\S9]{Salem}.
The correspondence with exponents at least two in Corollary~19 requires
finite support, no atom at \(2\) and \(\int (2-X)^{-1}\dd\nu\le 1/2\).
Example~22 illustrates the effect of dropping the inequality.
At the end of the same section, the degree-44 number in \eqref{poly} is
one of three test cases left undecided by finite searches. For this number
the sets of allowed orders tested there include
\(\{1,2,5,14,20,30\}\) and \(\{1,\ldots,10,12,14,18\}\).
The latter contains all indices \(j\) with \(\varphi(j)\le6\).
We remove the restriction on the supplement for this one case and allow
even measures of infinite support.

\subsection*{Strategy}
We use the residue reduction and local moment tests of
\cite[\S\S4.2--4.3, 6.1]{Chen}. The moving blocks of \cite[\S3]{Chen}
also provide a useful precedent for testing a distant block without
enumerating the distance. Here we first use six weights that are strictly
positive on the allowed support. This gives a short list of initial
moment patterns and a small upper bound for the exterior mass \(a\).
Even if \(a\) is exceptionally small, the growing term \(au^k\) eventually
reaches \(1/100\). At the first such \(k\), two families of positive
semidefinite matrices link the initial moments to the block starting at
\(k\). A difference operator confines the unknown \(au^k\) to one entry.
The resulting finite test excludes all the blocks. Both enumerations
are part of the proof and can be replayed from \cite{Code}.

\section{Algebraic checks and the residue reduction}\label{algebra}
The following rational and finite-field checks are performed in
\texttt{verify.py}. Recover \(F\) by subtracting multiples of
\(z^{22}(z+z^{-1})^j\), for \(j=22,\ldots,0\), to cancel the coefficient
of \(z^{22+j}\) at each step. The remainder is zero. Modulo \(127\),
\[
 X^{127^{22}}\equiv X\pmod F,\qquad
 \gcd(F,X^{127^r}-X)=1\quad(r=1,2,11).
\]
The first test allows only simple irreducible factors of degrees dividing
22. The other tests exclude all proper divisors. Thus \(F\) is irreducible
over \(\mathbb Q\).

There are sign changes in the disjoint open intervals
\(((j-1)/16,j/16)\) for
\[
 j\in\{-31,-30,-29,-28,-25,-22,-18,-15,-8,-5,-1,2,8,15,17,21,25,27,29,30,32\}
\]
and in \((2063288689/10^9,2063288690/10^9)\). These exhaust the degree.
Under a real embedding taking \(A\) into \((-2,2)\), the discriminant
\(A^2-4\) is negative. Thus \(z^2-Az+1\) is irreducible over
\(\mathbb Q(A)\), giving \([\mathbb Q(u):\mathbb Q]=44\).
All the conjugates apart from \(u,u^{-1}\) lie on the unit circle, so
\(u\) is Salem. Opposite signs of \(P\) at the dyadic endpoints give
\begin{equation}\label{dyad}
 1.285<\frac{W}{2^{89}}<u<\frac{W+1}{2^{89}}<1.286,\qquad
 W=795499761197667005241578191.
\end{equation}

For the upper bound take \(G\) with coefficients in ascending order
\[
\begin{split}
 (&0,7,19,-276,-609,1606,2964,-4399,-6168,6812,6894,\\
  &-6392,-4526,3747,1798,-1376,-425,307,55,-38,-3,2).
\end{split}
\]
Number the brackets of \(F\) from \(i=0\) to \(21\) in increasing order.
Bisect each using the sign of \(F\) until \(G\) has sign \((-1)^{21-i}\)
at both ends. The verifier checks these strict signs by rational arithmetic.
There is a zero of \(G\) between each consecutive pair of refined brackets.
This accounts for all 21 zeros.

The roots of \(Q_I\) are simple. A cyclotomic trace determines the
unordered pair of inverse roots of unity and hence their order, and
\(F\) is irreducible with a root above two. For a monic strict interlacer
\(h\), alternation gives \(h(r)/Q_I'(r)>0\) at every root \(r\) of \(Q_I\).
The partial fractions
\[
 \frac{h(X)}{Q_I(X)}=\sum_{Q_I(r)=0}\frac{h(r)}{Q_I'(r)}\frac1{X-r}
\]
have residues summing to one, by the leading terms. The coefficient of
\(X^{-j-1}\) at infinity is their \(j\)-th power moment, integral by
division by a monic integer polynomial. This supplies precisely a measure
excluded by Theorem~\ref{main}, with positive mass at \(A\).
It remains to prove the measure assertion.

\section{The initial moments}\label{prefix}
Suppose such a measure exists. Put
\(\ell(p)=\int p\dd\nu\), \(s_j=\ell(X^j)\), \(a=\nu(\{A\})\) and
\(c_j=\ell(C_j)\), where \(C_0=2,\ C_1=X,\ C_{j+1}=XC_j-C_{j-1}\).
Then \(c_j\in\Z\) and \(C_j(z+z^{-1})=z^j+z^{-j}\).

\begin{calculation}\label{first}
We have \(c_{164}\le319553\). Among \(c_1,\ldots,c_{57}\) the only
possible patterns are the following, with \(1\le f\le57\) and
\(\sigma\in\{-1,1\}\).
\begin{enumerate}
\item All entries vanish.
\item The only nonzero entry is \(c_f=\sigma\).
\item At multiples of \(f\) we have \(c_{hf}=\sigma^h\), and all other entries vanish.
\end{enumerate}
\end{calculation}

\subsection{Necessary conditions and finite supports}
Take \(D=10^9\) and
\[
 (y_0,y_1,y_2,y_3)=D^{-1}(-2D-1,2D+1,2063288689,2063288690).
\]
Use the six weights
\[
 1,\ L,\ U,\ LU,\ J,\ LJ,\qquad
 L=X-y_0,\quad U=y_3-X,\quad J=(X-y_1)(X-y_2).
\]
All are strictly positive on the allowed support, including its endpoints.
For each weight \(g\), the matrix
\(H_m(g)=(\ell(gX^{i+j}))_{0\le i,j<m}\) is positive definite if the
support has at least \(m\) points, by integrating the square of any
nonzero polynomial of degree less than \(m\) against \(g\dd\nu\).

Starting with \(s_0=1\), at step \(j=1,\ldots,164\) require
\(\det H_m(g)>0\) whenever \(j=2m-2+\deg g\) and \(m\ge1\),
subject to the boundary test below. Only the bottom right entry depends
on \(s_j\). Its cofactor is positive from previous steps, using the empty
determinant one. The two linear weights give opposite slopes at odd steps,
as do \(1,LU\) at even steps. Thus one need only intersect strict affine
inequalities and try each integer in the resulting finite interval.

Write \(\Delta_m=\det H_m(1)\), \(\Delta_0=1\). When \(\Delta_n>0\)
and the preceding minors are positive, let \(q_n\) be the monic orthogonal
polynomial of degree \(n\). The polynomial \(p_n=\Delta_n q_n\) is integral.
Indeed, replacing the last row of \(H_{n+1}(1)\) by
\((1,X,\ldots,X^n)\) and taking the determinant gives \(p_n\).
In particular
\[
 \ell(X^n p_n)=\Delta_{n+1}=\Delta_n\ell(q_n^2).
\]
If the support has exactly \(n\le82\) points, all earlier tests before step
\(2n\) involve sizes at most \(n\). At that step \(\Delta_{n+1}=0\),
and the only possible value of \(s_{2n}\) is
\[
 -\frac{1}{\Delta_n}\sum_{i=0}^{n-1} [X^i]p_n\,s_{n+i}.
\]
If integral, this value must be checked before imposing strict positivity.
The vanishing square forces \(p_n(A)=0\), so \(F\mid p_n\).
The computation tests divisibility for every such integral boundary.
No test succeeds. Larger and infinite supports give strict positivity
through step 164.

\subsection{Evaluation of the determinant tests}
Here are details to specify the faster implementation in \texttt{prefix.cpp}.
Write \(d=\Delta_n,\ b=\Delta_{n+1}\) and
\[
 T=d\ell(X^{n+1}p_n)+([X^{n-1}]p_n)b.
\]
The three-term recurrence, with \(p_0=1,\ p_{-1}=0\) and missing
coefficients zero, is
\begin{equation}\label{rec}
 d^2 p_{n+1}=(dbX-T)p_n-b^2p_{n-1}.
\end{equation}
Indeed, the coefficient of \(q_n\) in \(Xq_n\) is
\(\ell(X q_n^2)/\ell(q_n^2)=T/(db)\) by orthogonality.
For \(n>0\) the coefficient of \(q_{n-1}\) is the ratio of squared norms
\(\beta_n=b\Delta_{n-1}/d^2\). All earlier coefficients vanish.

For a monic \(g=\prod_{i=1}^k(X-x_i)\), with \(x_1<\cdots<x_k\), use
\begin{equation}\label{christoffel}
 \det H_m(g)=(-1)^{mk}\Delta_m
 \frac{\det(q_{m+j-1}(x_i))_{i,j=1}^{k}}
      {\prod_{i<j}(x_j-x_i)}.
\end{equation}
Apply the \(m\) functionals \(\ell(X^i\,\cdot)\), \(0\le i<m\), then
evaluation at the \(k\) points, to a basis through degree \(m+k-1\).
In the monic orthogonal basis the determinant is \(\Delta_m\) times
the evaluation determinant in \eqref{christoffel}. In the basis
\(1,\ldots,X^{k-1},g,\ldots,X^{m-1}g\), moving the last \(m\) columns
first gives the sign \((-1)^{mk}\) and two diagonal blocks with
determinants \(\det H_m(g)\) and the Vandermonde product. Both initial
changes of basis have determinant one. After the following simplifications,
the identities extend to missing or singular later moment data by clearing
denominators as polynomial identities. Only already positive minors are
needed in denominators.

At step \(2n\), substitute the recurrence into the two-column determinant
at \(x<y\) to obtain
\[
 (y-x)q_n(x)q_n(y)+\beta_n
 \big(q_{n-1}(x)q_n(y)-q_n(x)q_{n-1}(y)\big).
\]
Its required sign is \((-1)^n\) for \((y_0,y_3)\) because \(LU\) has
leading coefficient \(-1\), and \(+1\) for \((y_1,y_2)\).
At step \(2n+1\) require
\[
 (-1)^{n+1}p_{n+1}(y_0)>0,\qquad p_{n+1}(y_3)>0.
\]
For \(n>0\) the weight \(LJ\) also requires sign \((-1)^n\) for the
determinant with columns \(q_n,q_{n+1},Xq_{n+1}\) evaluated at
\(y_0,y_1,y_2\). The recurrence permits replacing \(q_{n+2}\) by
\(Xq_{n+1}\) in this determinant. In the second column the slope in
\(s_{2n+1}\) is proportional to the first column, so the cofactors of
the last column are constant. The program stores \(D^n p_n(y_i)\),
clears positive denominators and uses floor division to enforce the
strict bounds. In particular a strict upper bound \(v\) permits integers
only through \(-\lfloor-v\rfloor-1\).

\subsection{Counts and the first bound}
To evaluate \(c_n\), use the coefficients
\([X^{n-2j}]C_n=(-1)^j n\binom{n-j}{j}/(n-j)\)
for \(n>0\) and \(0\le 2j\le n\), by induction on the recurrence.
The search visits \(4{,}949{,}776\) nodes and checks \(70{,}566\)
integral boundaries, with zero divisible kernels. At the \(70{,}913\)
leaves the counts in Calculation~\ref{first}, assigning overlaps to the
first applicable pattern, are \(56{,}272,\ 12{,}812,\ 1{,}829\).
The maximum \(c_{164}\) is \(319553\). This proves the calculation.
Since \(|C_j|\le2\) on \([-2,2]\), \eqref{dyad} gives
\[
 a u^{164}\le c_{164}+2\le319555<5\cdot10^{-13}u^{164}.
\]
In particular \(0<a<5\cdot10^{-13}\). No lower bound on \(a\) is needed.

\section{A block at a variable distance}\label{moving}
Add the two pushforwards of \(\nu|_{[-2,2]}\) under
\(X\mapsto(X\pm i\sqrt{4-X^2})/2\), counting both images even at an
endpoint. The resulting circle measure \(\mu\) has mass \(2-2a\).
Its moments \(m_j=\int z^j\dd\mu\) are real and \(m_{-j}=m_j\). Thus
\[
 c_j=m_j+a(u^j+u^{-j}).
\]
Choose the least \(k\ge0\) with \(b=au^k\ge1/100\).
Then \(k>0\), \(b<u/100<1286/100000\) and \(\delta=au^{-k}=a^2/b<a/2\).
Define
\begin{equation}\label{block}
 e_j=c_{k+j}=m_{k+j}+bu^j+\delta u^{-j}\in\Z,\qquad 0\le j\le102.
\end{equation}
In particular \(|e_j-bu^j|\le2-2a+\delta<2\).

Take \(s\in\{-1,1\}\), \(t\in\{0,1\}\), \(2n+t\le102\), and index
vectors and matrices from 0 to \(n\). The matrix
\[
 N_{il}=m_{i-l}+s m_{k+t+i+l}
\]
is positive semidefinite. Indeed its quadratic form on the real coefficient
vector of \(p\) is the integral of
\(|p(z)|^2+s\operatorname{Re}(z^{k+t}p(z)^2)\ge0\).
Put
\[
 K_{il}=c_{|i-l|},\quad E_{il}=e_{i+l+t},\quad w_i=u^i,\quad v_i=u^{-i}.
\]
Let \(D_u\) be lower bidiagonal with diagonal 1 and subdiagonal \(-u\).
Then \(D_u w=\ee\), the first coordinate vector.
For \(h=D_u v\), \(h_0=1\) and \(h_i=(1-u^2)u^{-i}\) for \(i>0\).
Summing a geometric series gives \(\|h_{>0}\|^2\le u^2-1<1\).

\begin{lemma}\label{positive}
For \(B=D_u(K+s(E-bu^tww^\top))D_u^\top\), the matrix
\(B+\operatorname{diag}(0,2aI_n)\) is positive definite.
The only explicit occurrence of \(b\) in \(B\) is in entry \((0,0)\).
\end{lemma}
\begin{proof}
By \eqref{block} and the identity
\(u^{|i-l|}+u^{-|i-l|}=w_i v_l+v_i w_l\),
\[
 B-D_uND_u^\top
 =a(\ee h^\top+h\ee^\top)+s\delta u^{-t}hh^\top.
\]
On \((x_0,y)\) this has quadratic form at least
\(a(x_0^2-\|y\|^2)-2\delta(x_0^2+\|y\|^2)\) by Cauchy--Schwarz.
Adding \(2a\|y\|^2\) leaves a positive lower bound for each nonzero
vector since \(2\delta<a\). The last assertion follows from \(D_u w=\ee\).
\end{proof}

\section{An integer test for the moving block}\label{test}
Set \(S=2^{57}\), \(V=\lfloor Su\rfloor=185216721426152392\) by
\eqref{dyad}, and \(q=Sb\). The parameter \(q\) is real.
With \(\trunc\) denoting truncation towards zero, define
\begin{align*}
 M(x)&=\trunc(Vx/S),\\
 d_j&=Se_j-\trunc(We_{j-1}/2^{32}) &&(j\ge1),\\
 b_j&=d_j-M(d_{j-1}) &&(j\ge2),\\
 T_r&=(S+M(V))c_r-V(c_{|r-1|}+c_{r+1}) &&(0\le r<n).
\end{align*}
The names of \(S,W\) in \texttt{shift.cpp} are \texttt{R,H}.

\subsection{Bounds on the integers}
By \eqref{dyad} and \eqref{block},
\[
 |e_j|<2+(1286/100000)u^{102}<2^{36},\qquad
 e_0\in\{-1,0,1,2\}.
\]
The growing terms cancel in \(|e_j-u e_{j-1}|<2(1+u)\).
Approximating \(Su\) by \(W/2^{32}\) gives
\[
 |d_j-S(e_j-u e_{j-1})|<1+2^{36}/2^{32}=17.
\]
Consequently \(|d_j|<5S\) and \(|b_j|<12S\).
For \(j>0\), with \(P_j=\trunc(We_{j-1}/2^{32})\),
the routine \texttt{grow} tries every integer in
\(((P_j-5S)/S,(P_j+5S)/S)\) subject to \(|e_j|<2^{36}\).

\subsection{One-sided rounding of the matrix}
For each \(s,t,n\) above form the symmetric matrix \(R\) by
\begin{align*}
 R_{00}&=S(2+s e_t)+1-squ^t,\\
 R_{i0}&=Sc_i-Vc_{i-1}+s d_{i+t} &&(i>0),\\
 R_{il}&=T_{|i-l|}+s b_{i+l+t}+2^{21}[i=l] &&(i,l>0).
\end{align*}
Brackets indicate truth values, either zero or one.

\begin{lemma}\label{rounded}
For every block arising from the proposed measure, \(R\) is positive definite.
\end{lemma}
\begin{proof}
Compare with \(SB\) before adding the diagonal allowances \(1,2^{21}\).
The corner is exact. The first column has error below \(2+17\) since
\(|c_j|\le2\) for \(0\le j\le51\). The error in \(M(V)\) relative to
\(Su^2\) is less than \(1+2u<4\), so \(T_r\) approximates
\(S((1+u^2)c_r-u(c_{|r-1|}+c_{r+1}))\) with error below 12.
The error in \(b_j\) relative to \(S(e_j-2ue_{j-1}+u^2e_{j-2})\) is
below \(17+1+5+17u<45\) since \(|d_{j-1}|<5S\).
These are the corresponding entries of the two filtered blocks.

Thus every entry error is below 64 in magnitude. The lower block error
has operator norm at most \(64n\), and the coupling error column \(r\)
has \(\|r\|^2\le64^2 n\). Use
\(2|x_0 r^\top y|\le x_0^2+\|r\|^2\|y\|^2\).
The diagonal allowances absorb these errors and the correction in
Lemma~\ref{positive}, since \(2aS+51(64+64^2)<2^{21}\).
\end{proof}

\subsection{Elimination and the surviving scalar parameter}
Eliminate indices \(h=1,\ldots,n\) successively, keeping index zero.
With pivot \(p=R_{hh}\), update all remaining entries by
\[
 R_{il}\ \gets\ R_{il}-\trunc(R_{ih}R_{lh}/p)+[i=l](1+127[i>0]).
\]
Each pivot must be positive. In fact the exact Schur complement of a
positive definite matrix is positive definite. Relative to it, prior to
the diagonal allowances, each error has magnitude below one and the
corner error is nonnegative. As in Lemma~\ref{rounded}, the lower block
error norm and the squared norm of the coupling error are each at most 51.
The allowances \(1,128\) suffice since \(128>51+51\).
Induction proves strict positivity of the final corner.

Only the corner contains \(q\), so the final tests have the form
\(C_{s,t}-squ^t>0\) with integral \(C_{s,t}\).
For \(x=-C_{-,0},\ y=C_{+,0},\ p=-C_{-,1},\ r=C_{+,1}\),
one needs \(x<q<y\) and \(p<qu<r\).
Since \(S/100\le q<1286S/100000\) and \(V<Su<V+1\), the following
are necessary.
\begin{align*}
 x&<y,& 100000x&<1286S,& 100y&>S,\\
 p&<r,& 100000p&<1286(V+1),& 100r&>V,\\
 xV&<rS,& pS&<y(V+1).
\end{align*}
For example \(xV<qV<quS<rS\) because \(q>0\), even if \(x\) is
negative. The routine \texttt{consistent} uses only the first line
until the odd parity becomes available.

\section{Exhaustion and reproducibility}\label{end}
The patterns of Calculation~\ref{first} give \(1+2\cdot57+2\cdot28=171\)
distinct length-57 templates. If \(2f>57\), the third pattern is already
a singleton. Retain their prefixes through length 51 in a tree, sharing
identical prefixes. This gives \(4{,}004\) vertices including the root.

\paragraph{Traversal.}
Start at the empty prefix and the empty block. At step \(j=2n+t\),
each of the two matrices for parity \(t\) gains row and column \(n\).
For \(j=2n>0\), branch over the children in the prefix tree to choose
\(c_n\). This is the first time it is needed. Only \(T_r\) with
\(r\le n-1\) occurs in the lower block. For \(n>0\) only the diagonal
of the new row involves \(e_j\), through \(s b_j\). All old principal
entries and their elimination steps are unchanged. Eliminate the new
row against the stored earlier rows, postponing the additive term
\(s b_j\) until the candidate is chosen. For \(n=0\) use the corner
directly. For each allowed \(e_j\), test the new pivots and corner
inequalities for the two signs, retaining the latest tests for the
other parity. Recurse only on success. Deeper calls for a given parity
write only higher rows. If the two blocks of moments overlap, treating
their entries as separate choices can only enlarge the search.

\paragraph{Early exits and arithmetic.}
For a feasible block \(|T_0|<8S\), since \(c_0=2,\ |c_1|\le1\)
and \(u<1.286\). Lower diagonals start below \(8S+12S+2^{21}\)
and increase by at most \(51\cdot128\) in total. The actual corner is
below \(5S\) throughout since \(|e_0|,|e_1|\le2\) and \(qu^t<S\)
(in fact \(qu^t<0.017S\)). Positive definiteness bounds all
off-diagonal magnitudes by \(24S\) at every stage.

A provisional diagonal still missing \(s b_j\) cannot become positive
if it is at most \(-12S-51\cdot128\). A corner integer part at most
\(-S\) cannot be rescued by \(-squ^t\). These facts justify the
early rejections in \texttt{row} and \texttt{eval}.
Signed 64-bit words hold magnitudes below \(64S\). The routine
\texttt{fit} checks narrowed updates against \(60S\).
Products in elimination and high-precision prediction use signed
128-bit integers, with \((24S)^2<2^{124}\) and \(W|e_j|<2^{126}\).
Divisions in elimination have positive pivots. Assertions are enabled,
and the replay checks the shift computation for undefined behavior.

\begin{calculation}\label{last}
There is no surviving block of length 103.
\end{calculation}
The traversal in \texttt{shift.cpp} visits \(1{,}131{,}014\) shared nodes.
The last six counts, with length measured in entries \(e_j\), are
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Length &98&99&100&101&102&103\\
\midrule
Survivors &47&14&8&4&2&0\\
\bottomrule
\end{tabular}
\end{center}
The program exits with an error on either a surviving length-103 block
or exceeding two million nodes. Neither exit is reached.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Every proposed measure passes the necessary initial tests or gives a
divisible kernel. No such kernel occurs. By Calculation~\ref{first}
the first 51 entries follow a path in the prefix tree, and the exterior
mass yields a block \eqref{block}. Lemmas~\ref{positive} and
\ref{rounded} and the elimination estimates ensure that all its prefixes
pass the tests. This contradicts Calculation~\ref{last}.
The residue argument and the polynomial \(G\) in Section~\ref{algebra}
give the two interlacing assertions.
\end{proof}

\paragraph{Replaying the computations.}
Obtain the public release \cite{Code}. From its root, with Python 3.9
or later, a C++17 compiler supporting signed 128-bit integers and the
undefined-behavior sanitizer, and GMP including its C++ interface, run
\begin{verbatim}
python3 -I -B -S verify.py
\end{verbatim}
If necessary set \texttt{GMP\_PREFIX} to the directory containing the
GMP \texttt{include} and \texttt{lib} directories and \texttt{CXX} to
the compiler. The driver reconstructs the algebraic inputs, compiles
both programs in a temporary directory and repeats the searches offline.
Expected output includes
\begin{small}
\begin{verbatim}
prefix nodes 4949776, integral boundaries 70566, divisible by F 0
leaves 70913, forms 56272 12812 1829, maximum 319553
shift trie 4004, nodes 1131014, depths 98..103: 47 14 8 4 2 0
\end{verbatim}
\end{small}
The proof depends on the correctness of these computations and their
implementations. It has not been formally verified in a proof assistant.

\paragraph{Provenance and AI use.}
This paper expands the public research note \cite{Code}.
Xuchen Zhang directed the project and coordinated the release.
AI systems led the mathematical investigation, implementation,
verification and writing, including the preparation of this manuscript.
The computations were rerun from the released source. This work has
not been peer reviewed. No claim of priority is made.

\end{document}